\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage{tikz}
\usetikzlibrary{positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\sharedtheorem{maintheorem}{Theorem}
\sharedtheorem{maincorollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{assumption}{Assumption}
\sharedtheorem{example}{Example}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{maincorollary}{Corollary}{Corollaries}
\crefname{appendix}{Appendix}{Appendices}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Cd}{\mathbb{C}^2_{\mathrm{d}}}
\newcommand{\Cr}{\mathbb{C}^2_{\mathrm{r}}}
\newcommand{\PPd}{\mathbb{P}^2_{\mathrm{d}}}
\newcommand{\PPr}{\mathbb{P}^2_{\mathrm{r}}}

\newcommand{\tL}{\widetilde{L}}
\newcommand{\tl}{\tilde{l}}
\newcommand{\tD}{\widetilde{D}}
\newcommand{\hX}{\widehat{X}}
\newcommand{\hL}{\widehat{L}}
\newcommand{\hf}{\hat{f}}

\newcommand{\sg}[1]{\langle #1\rangle}

\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother

\newcommand{\OBtrees}{2.1}           %
\newcommand{\OBleafcoprime}{6.4}     %
\newcommand{\OBsecrange}{2.2}        %
\newcommand{\OBnotation}{1.3}       %
\newcommand{\PBsecline}{3.4}        %
\newcommand{\PBplaces}{3.6}         %
\newcommand{\PBline}{3.7}           %
\newcommand{\OBpuiseux}{2.1}         %
\newcommand{\OBpairs}{2.2}           %
\newcommand{\OBnormalized}{2.8}      %
\newcommand{\OBclass}{2.9}           %
\newcommand{\OBshape}{2.10}           %
\newcommand{\OBshapeprop}{5.12}      %
\newcommand{\OBdata}{5.17}           %
\newcommand{\OBrelations}{6.1}      %
\newcommand{\OBcoordinates}{8.1}    %
\newcommand{\OBdegrees}{8.2}        %
\newcommand{\OBdegreeratio}{8.4}     %
\newcommand{\OBdet}{3.1}             %
\newcommand{\OBcommon}{3.9}          %
\newcommand{\OBfirststage}{4.4}      %
\newcommand{\OBsecondstage}{4.5}     %
\newcommand{\OBeqnine}{Or9}          %
\newcommand{\OBeqSone}{9.1}          %
\newcommand{\OBpositive}{6.2}       %
\newcommand{\OBbranch}{2.1}          %
\newcommand{\OBnonproper}{2.6}       %
\newcommand{\OBrange}{2.3}           %
\newcommand{\OBclosed}{6.2}          %

\title[Local models of Orevkov maps]{Local models of Orevkov maps over the singular points of the
branch curve}
\author{Ryosuke Adachi}
\date{December 12, 2026}

\begin{document}

\begin{abstract}
Orevkov maps are possible counterexamples to the plane Jacobian conjecture of the kind that
Orevkov considered. A companion paper proves the relations that Orevkov stated between the
numerical data of these Keller maps. We show that no Orevkov map has the data of three solutions
of the relations, of topological degrees $16$, $21$ and $22$.
Over each singular local branch of the
branch curve with one characteristic pair, the germ of the map has one of finitely many numerical
local models. Over the local branches with two characteristic pairs that occur, its local degree is
bounded. A count of their local degrees
proves the result for all Keller maps with a compactification of a certain form. In particular,
no Keller map has Borisov's First Framework.
This also follows from known results on the degrees, and the count answers Borisov's question
with a reason that does not use them. In suitable coordinates, the solution of degree $21$
gives the degrees $(72,108)$, the only pair with maximum below $125$ that Guccione, Guccione,
Horruitiner and Valqui leave open. As a statement on degrees, our result is new only for this
solution and only for Orevkov maps. The enumerations in the proof are formalized in Lean~4.
\end{abstract}

\maketitle
{\hypersetup{linkcolor=black}\tableofcontents}

\section{Introduction}\label{sec:intro}

A \emph{Keller map} is a polynomial map from a complex affine space to itself whose Jacobian
determinant is a non-zero constant. The Jacobian conjecture asserts that every Keller map is injective
\cite{BCW1982,vandenEssen2000,Keller1939}. In 2026, Alp\"oge gave a Keller map $\C^3\to\C^3$
that is not injective \cite{AlpogeX}. Its products with identity maps show that the conjecture is
false in every dimension at least three. The case of dimension two, the plane Jacobian
conjecture, remains open.

This paper continues \cite{PaperI} on possible counterexamples in the plane, that is,
non-injective Keller maps $F=(P,Q)\colon\Cd\to\Cr$, where the domain $\Cd$ and the range $\Cr$
are two copies of $\C^2$. We write $N$ for the topological degree of
$F$.
The points over which $F$ is not proper form a curve $D\subset\Cr$, the branch curve of $F$.
A boundary curve is a curve of the boundary of a compactification of the domain, and a dicritical
component is a boundary curve that is mapped onto a component of the closure of $D$.
Orevkov \cite[\S2.4]{Orevkov2001} considered the maps with one
dicritical component whose branch curve has one place at infinity and two characteristic pairs
there, under one more condition.
In \cite{PaperI}, this condition is stated without coordinates. It asks that one curve $L_1$ of the
boundary of the compactification of the range that resolves the closure of $D$ at infinity
be unsplit, that is, that exactly one boundary curve be mapped onto $L_1$. The maps with these
properties are the \emph{Orevkov maps} \cite[Definition~\OBclass]{PaperI}. Orevkov stated the shape of the boundary
of a compactification of the domain and relations between numbers attached to its curves, the
\emph{numerical data}, and \cite{PaperI} proves both. The numerical data include the ramification
index $n$ of the compactification along its dicritical component $\tD$ and the degree $m$ of $\tD$
over the closure of $D$. They also include the determinant $d_H$ of the chain $H$ of boundary curves that
is mapped to a point of $\Cr$.
Here, a chain is a curve whose dual graph is a path, and its determinant is that of minus its
intersection matrix.

\subsection{Results}

Let $\Gamma_D$ be the semigroup at infinity of $D$, the set of the orders of the poles, on
the place of $D$ at infinity, of the polynomial functions on the range that do not vanish on $D$.

\begin{maintheorem}\label{thm:local}
Let $F$ be an Orevkov map. Then $(N,n,d_H,\Gamma_D)$ is none of
\[
  (16,5,3,\sg{6,9,5}),\qquad (21,5,2,\sg{8,12,7}),\qquad (22,10,1,\sg{4,6,3}) .
\]
\end{maintheorem}

These are the data of three solutions of Orevkov's relations, the relations between the
numerical data proved in \cite[Proposition~\OBrelations]{PaperI}, all with $m=1$
\textup{(}\cref{cor:cusps}\textup{)}. The Lean files of \cref{sec:computations} define the three
solutions and check the relations.
In polynomial coordinates in which $P$ has two points at infinity
\cite[Theorem~\OBcoordinates]{PaperI}, they give the degrees $(99,66)$, $(72,108)$ and
$(72,48)$ \cite[Proposition~\OBdegrees]{PaperI}, the degrees of \cite[(16)]{Orevkov2001}.
Their maximal degrees are below $125$, the range of the result of Guccione, Guccione, Horruitiner
and Valqui on degrees \cite[Theorem~2.1]{GGHV}, and the count below excludes them. It does not exclude the solution with $N=9$
\textup{(}\cref{rem:S1-cusps}\textup{)}.

Let $T$ be the normalization of the range in the function field of the domain. It has at most one
singular point, a cyclic quotient singularity obtained by contracting a chain of boundary curves,
so at every point of $T$ over $D$, the link of $T$
is a lens space.
This leaves finitely many numerical local models for the germ of the map from $T$ to the range
over a singular local branch of $D$ with one characteristic pair \textup{(}\cref{def:local-model}\textup{)}.
The local degree is bounded over the local branches with two characteristic pairs that occur
\textup{(}\cref{lem:cable}\textup{)}. These are integers, such
as degrees and ramification indices, that describe the map of the links as a fiber-preserving map
of Seifert fibered spaces. The excesses of the local degrees over $n$ add up to $N-1-n$, by the Euler characteristic of $T$. For $n=5$, the excess at a point of $T$
is at most the $\delta$-invariant of the local branch of $D$ that it maps onto, plus one at the
singular point of $T$. At the
points whose local branch has two characteristic pairs, this bound comes from the cable lemma
\textup{(}\cref{lem:cable}\textup{)}, on coverings of the $3$-sphere branched along a cable of
the trefoil knot. As the $\delta$-invariants add up to at most the number of gaps of $\Gamma_D$,
the excesses add up to at most this number plus one.
For $N=16$, they would add up to $10$, but $\sg{6,9,5}$ has $7$ gaps, and for $N=21$, to $15$,
but $\sg{8,12,7}$ has $13$ gaps. For $n=10$, the local degrees at the singular local branches are
$15$ or $20$, so every excess is a multiple of $5$, and $N-1-n=11$ is not.
The proof uses only a compactification of the domain with simple normal crossings in which the
boundary curves that do not lie over the line at infinity form one linear chain. The last curve of
the chain is mapped birationally onto the closure of $D$, and the others to a point. This is the condition
$(\mathrm{Cpt})$ of \cref{def:H}, which does not mention Orevkov maps. \Cref{thm:cusps}
excludes the three quadruples for every Keller map that satisfies $(\mathrm{Cpt})$, and
\cref{thm:local} follows \textup{(}\cref{cor:cusps}\textup{)}.

Borisov \cite{Borisov2019} describes compactifications of a possible counterexample by
combinatorial data that he calls frameworks. His computer calculation finds no map with his First
Framework, which he does not claim as a proof \cite[\S3 and Remark~3]{Borisov2019}, and he asks for a simple reason why no map has it \cite[\S6, Question~1]{Borisov2019}.
The count gives such a reason.

\begin{maincorollary}\label{cor:borisov}
No Keller map has compactifications of the domain and of the range as in the First Framework of
\cite[\S\S2--3]{Borisov2019}.
\end{maincorollary}

The statement of \cref{cor:borisov} also follows from earlier results on the degrees. A map with
the First Framework has the degrees $(99,66)$ \cite[\S3]{Borisov2019}, which are excluded for all
Keller maps \textup{(}\cref{subsec:earlier}\textup{)}. What
the count adds is a reason that does not use the degrees.

\subsection{Relation to earlier work}\label{subsec:earlier}

The solutions with $N=16$ and $N=22$ give the degrees $(99,66)$ and $(72,48)$. Guccione,
Guccione, Horruitiner and Valqui exclude these degrees for all Keller maps, together with every
pair of degrees with maximum below $125$ except $(72,108)$ \cite[Theorem~2.1]{GGHV}. They reduce
$(72,108)$, the degrees of the solution with $N=21$, to two cases, named by a corner $A_0$ of the
Newton polygons, and exclude the case $A_0=(9,27)$ \cite[\S\S2, 5]{GGHV}. So, as a statement on degrees,
\cref{thm:local} is new only for $N=21$, and only for Orevkov maps. An Orevkov map with the data of
$N=21$ would not be in the case $A_0=(9,27)$, so it is not covered by the exclusion there
\textup{(}\cref{prop:gghv-case}\textup{)}.
Preprints that have not been refereed, first \cite{Helali2026} and later \cite{SantibanezLeal2026}
and \cite{McCrary2026}, announce computer-assisted proofs that exclude both normal forms of
\cite[Proposition~4.3]{GGHV} for the case $A_0=(8,28)$. With \cite[\S5]{GGHV}, this excludes the
degrees $(72,108)$ if that proposition is correct and exhaustive. The proof of \cref{thm:local} does not use the degrees. The invariants of Borisov's
First Framework are those of the solution with $N=16$ \textup{(}\cref{prop:borisov}\textup{)}.
For Orevkov maps, the solution with $N=22$ also violates the coprimality at the twigs
\cite[Remark~\OBleafcoprime]{PaperI}.
These are two conditions, each of which says that the ramification index along a boundary curve is
prime to the determinant of a twig at that curve, a chain attached to it at one of its ends.
The solutions with $N=16$ and $N=21$ satisfy them, and
\cref{thm:cusps} excludes all three for every map that satisfies $(\mathrm{Cpt})$.
For $n=5$, the rows with $p=1$ of \cref{tab:models} are our numerical local models at smooth
points of $T$. They are exactly the germs with ramification index $5$ over the cusps with
$(\alpha-1)(\beta-1)/2\le13$ in Orevkov's classification of germs of maps $\C^2\to\C^2$
\cite[Theorem~2]{Orevkov2025}, which also constructs them. We
know of no earlier treatment of the germs of the map from $T$ to the range at a singular point of
$T$ or of the cable lemma
\textup{(}\cref{lem:cable}\textup{)}.

\subsection{Notation}\label{subsec:notation}

We use the notation of \cite[\S\OBnotation]{PaperI}. An object of the range is written with a
plain letter, and the corresponding object of the domain with the same letter and a tilde. A
letter that names a space, a curve, a point, a map or a coordinate is used on one side only. The
letter $D$ denotes the branch curve, its closure in $\PPr$ and its proper transforms. A
\emph{branch} of a tree of curves at a vertex is the closure of a connected component of the
complement of the vertex \cite[\S\OBtrees]{PaperI}, and a local branch of a germ of a curve is
always called a local branch. \Cref{tab:notation,tab:conventions} list the objects, accents and
letters, and \cite[Definition~\OBdata]{PaperI} Orevkov's names.

\begin{table}[H]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Object & Domain & Range\\\midrule
affine and projective plane & $\Cd\subset\PPd$ & $\Cr\subset\PPr$\\
line at infinity & $\tl$ & $l$\\
compactification & & $X$\\
minimal compactification & $\hX$, with $\hf\colon\hX\to X$ & \\
other compactifications & $Z$, $Y$ & $X_{\mathrm B}$\\
boundary & $\hL=\hX\setminus\Cd$, $\hL_\infty=\hf^{-1}(L)$ & $L=X\setminus\Cr$\\
distinguished curves & $\tL_1$, $\tL_2$, $\tD$ & $L_1$, $L_2$, $D$\\
determinants & $\tilde d_D$, $\tilde d_2$; $d_H$, $d_\infty$ & $d_D$, $d_2$; $d_R$, $d_2'$, $d_Q$\\
normalization \textup{(}\cref{sec:setting}\textup{)} & $T\supset\Cd$, with $\pi\colon T\to\Cr$ & \\
its curve and its points & $R=T\setminus\Cd$, $\zeta\in R$ & \\
\bottomrule
\end{tabular}
\caption{The notation for the two sides. The objects are defined in
\cref{sec:setting,sec:orevkov,sec:borisov} and in \cite{PaperI}.}
\label{tab:notation}
\end{table}

\begin{table}[H]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Example\\\midrule
hat & minimal compactification, on the domain side & $\hX$, $\hL$\\
bar & only in Borisov's notation, quoted in \cref{sec:borisov} & \\
$d$ with an index & determinant of the chain or branch of that name & $d_R=\det\gamma_R$, $\tilde d_2=\det\tilde\gamma_2$\\
prime & the other branch at a vertex & $d_2'$\\
index $1$, $2$ & the curve $L_1$, $L_2$, or $\tL_1$, $\tL_2$ & $\gamma_2$, the twig of $L$ at $L_2$\\
$n$ & ramification index along a curve & $n$, along $\tD$\\
$\iota$ & ramification index at a point & $\iota_D$\\
$m$ & degree of the restriction to a curve & $m$, of $\hf|_{\tD}$\\
\bottomrule
\end{tabular}
\caption{Accents and letters. The accents have no other meaning.}
\label{tab:conventions}
\end{table}

\subsection{Organization}

\Cref{sec:setting} states the condition $(\mathrm{Cpt})$ and \cref{thm:cusps}. \Cref{sec:orevkov,sec:borisov}
derive \cref{thm:local} and \cref{cor:borisov} from it, and \cref{sec:global,sec:models,sec:proof} prove it.
\Cref{sec:open} states open questions, and the appendices prove the cable lemma and list the scripts
and the formal statements.

\subsection{AI disclosure}

The proofs, the computations, the Lean formalization and the text were produced with Claude
Fable~5.2 and Claude Opus~5.5.
The author directed the research, chose the problems and the standards for publication, and
edited the manuscript. The author is responsible for the submission.
\section{The condition (Cpt) and the theorem}\label{sec:setting}

This section states the condition $(\mathrm{Cpt})$ on a compactification of the domain and the
theorem that excludes three of its invariants. Topology is the classical topology, and $\chi$ is
the Euler characteristic.
A \emph{local branch} of a curve at a point is an irreducible component of its germ there, and
$\delta(B)$ is the $\delta$-invariant of a local branch $B$.

For a tree $\Gamma$ of smooth rational curves, we use the determinant $\det\Gamma$
\textup{(}equal to $1$ if $\Gamma$ is empty\textup{)} and linear chains as in \cite[\S\OBtrees]{PaperI}.
A \emph{twig} of $\Gamma$ at a component $t$ is a branch at $t$ \textup{(}\cref{subsec:notation}\textup{)}
that is a linear chain and meets $t$ in a curve at one of its ends.

\subsection{The normalization and the semigroup at infinity}

Let $F=(P,Q)\colon\Cd\to\Cr$ be a Keller map with $N\ge2$ preimages of a general point. Let
$\pi\colon T\to\Cr$ be the normalization of $\Cr$ in the function field of $\Cd$. Then $T$ is a
normal affine surface, $\pi$ is finite of degree $N$, and $\Cd$ is an open subset of $T$ with
$\pi|_{\Cd}=F$. Indeed, the coordinate ring of $T$ is the integral closure of that of $\Cr$ in
the function field of $\Cd$ \cite[Definition~4.1.24 and the text after it]{Liu2002}. Its elements
are integral over the coordinate ring of $\Cd$. As that ring is integrally closed, they lie in it.
So $F$ factors through $T$, and $\Cd\to T$ is an open immersion by Zariski's Main Theorem
\cite[Corollary~4.4.6]{Liu2002}. Let $R=T\setminus\Cd$. The \emph{branch curve} of $F$
is $\pi(R)$, the curve $D$ of \cite[Definition~\OBbranch]{PaperI}.
It is the set of points over which $F$ is not proper \cite[Lemma~\OBnonproper]{PaperI}.
Let $S$ be a smooth projective surface that contains the domain $\Cd$ as an open subset and on
which $F$ extends to a morphism $F_S\colon S\to\PPr$. The \emph{dicritical components} of $F$ are
the components $C$ of $S\setminus\Cd$ for which $F_S(C)$ is a curve other than the line at
infinity \cite[Definition~\OBbranch]{PaperI}.

Let $D\subset\Cr$ be an irreducible curve with one place at infinity, and let $\Gamma_D$ be its
semigroup at infinity \textup{(}\cref{sec:intro}\textup{)}. If $D$ is the image of a polynomial map $\varphi=(\varphi_1,\varphi_2)\colon\C\to\Cr$
that is injective outside finitely many points, then $\Gamma_D$ is the set of the degrees of the
non-zero polynomials in $\varphi_1$ and $\varphi_2$.

\subsection{The condition}

The condition asks for a compactification of the domain in which the boundary curves that do not
lie over the line at infinity of the range form one linear chain.

\begin{definition}\label{def:H}
We say that $F$ \emph{satisfies $(\mathrm{Cpt})$} if there is a smooth projective surface
$Z\supset\Cd$ with the following properties. Its boundary $Z\setminus\Cd$ has simple normal
crossings, and $F$ extends to a morphism $F_Z\colon Z\to\PPr$.
Let $Z_\infty\subset Z$ be the
preimage of the line at infinity $l$ of $\PPr$.
\begin{enumerate}[label=\textup{(Cpt\arabic*)}, ref=\textup{(Cpt\arabic*)}]
\item\label{H1} The union of the boundary components not contained in $Z_\infty$ is connected,
and its dual graph is a linear chain $C_1,C_2,\dots,C_k$. Only $C_k$ meets $Z_\infty$,
transversally in one point. The morphism $F_Z$ maps $C_k$ onto a curve and each of
$C_1,\dots,C_{k-1}$ to a point.
\item\label{H2} The morphism $F_Z$ maps $C_k$ birationally onto its image.
\end{enumerate}
The \emph{invariants of $(\mathrm{Cpt})$} of such a map are $(N,n,d_H,\Gamma_D)$. Here, $n$ is the
ramification index of $\pi$ along $R$. Let $H=C_1\cup\dots\cup C_{k-1}$. The number $d_H$ is the
absolute value of the determinant of the intersection matrix of $C_1,\dots,C_{k-1}$, and $d_H=1$ if
$k=1$, that is, if $H$ is empty. The branch curve $D=\pi(R)$ is
the affine part of $F_Z(C_k)$. By \ref{H2}, it is the image of a polynomial map $\varphi\colon\C\to\Cr$ that is
injective outside finitely many points, and $\Gamma_D$ is its semigroup at infinity.
\end{definition}

The boundary $Z\setminus\Cd$ is a tree of smooth rational curves. Indeed, the proof of
\cite[Lemma~\OBcommon\,(b)]{PaperI} uses only that $Z$ is a smooth projective compactification of
$\Cd$ whose boundary has simple normal crossings. Under \ref{H1}, by the Stein factorization
\cite[Chapter~III, Corollary~11.5]{Hartshorne1977} of $Z\setminus Z_\infty\to\Cr$, $T$ is
obtained from $Z\setminus Z_\infty$ by contracting $H$ to a point, and $R$
is the image of $C_k\setminus Z_\infty$. As $C_k\cong\PP^1$ meets $Z_\infty$ in one point, $R$ is
homeomorphic to $\C$.

\begin{theorem}\label{thm:cusps}
Let $F$ satisfy $(\mathrm{Cpt})$. Then its invariants $(N,n,d_H,\Gamma_D)$ are none of
\[
  (16,5,3,\sg{6,9,5}),\qquad (21,5,2,\sg{8,12,7}),\qquad (22,10,1,\sg{4,6,3}) .
\]
\end{theorem}
\section{Orevkov maps}\label{sec:orevkov}

This section derives \cref{thm:local} from \cref{thm:cusps}. Let $F$ be an Orevkov map
\cite[Definition~\OBclass]{PaperI}. Its branch curve $D$ has one place at infinity and two
characteristic pairs there \cite[Definition~\OBpairs]{PaperI}.
The surface $X$ is the compactification of the range in which the closure of $D$ is resolved at
infinity, and $L=X\setminus\Cr$ is its boundary \cite[\S\OBsecrange]{PaperI}. The minimal compactification
$(\hX,X,\hf)$ of $F$ \cite[Definition~\OBnormalized]{PaperI} has the boundary $\hL=\hX\setminus\Cd$,
and $\hL_\infty=\hf^{-1}(L)$. By \cite[Proposition~\OBshapeprop]{PaperI}, $\hL$ has simple normal
crossings and the properties (Sh1)--(Sh6) and (Sh7$'$) of \cite[Definition~\OBshape]{PaperI} hold.
By (Sh1), the
components of $\hL$ that are not contained in $\hL_\infty$ form a linear chain $\tD\cup H$ with end
the dicritical component $\tD$. The map $\hf$ ramifies along $\tD$ with index $n$,
$\hf|_{\tD}\colon\tD\to D$ has degree $m$, the chain $H$ has determinant $d_H$ and is mapped to
a point of $\Cr$, and $\tD$ meets $\hL_\infty$ in one point.
The numerical data
\cite[Definition~\OBdata]{PaperI} include $N$, $n$, $m$, $d_H$, the determinants $d_R$, $d_D$,
$d_2'$, $d_2$, $d_Q$ of curves of $L$ and $\tilde d_D$, $\tilde d_2$ of curves of $\hL$, the numbers $n_1$,
$m_1$, $k_R$, $\iota_D$, $\iota_2$ of \cite[(Sh2), (Sh3) and (Sh6)]{PaperI}, and $d_\infty=\det\hL_\infty$.
The determinant $d_\infty$ is negative \cite[Lemma~\OBpositive]{PaperI}.

\begin{lemma}\label{lem:class-H}
Let $F$ be an Orevkov map with $m=1$. Then $F$ satisfies $(\mathrm{Cpt})$, and the numbers $n$ and
$d_H$ of its invariants of $(\mathrm{Cpt})$ are the numbers $n$ and $d_H$ of its numerical data.
\end{lemma}

\begin{proof}
Let $Z=\hX$, and let $F_Z\colon Z\to\PPr$ be the composition of $\hf$ and of $X\to\PPr$, so that
$Z_\infty=\hL_\infty$. By (Sh1), as stated before the lemma, and as $\hL$ has simple normal
crossings and $\hf(H)$ is a point of $\Cr$, \ref{H1} holds with $C_k=\tD$ and with $H$ as the
chain $C_1\cup\dots\cup C_{k-1}$ of \cref{def:H}. As $m=1$, \ref{H2} holds. The ramification
index along $R$ is that of $\hf$ along $\tD$, and the determinant of $H$ is $d_H$.
\end{proof}

\begin{lemma}[The semigroup at infinity]\label{lem:semigroup}
Let $D\subset\Cr$ be an irreducible curve with one place at infinity and two characteristic
pairs there, and let $d_R$, $d_D$, $d_2'$, $d_2$ be the determinants of the curves of the boundary
$L$ of the surface $X$ of \cite[\S\OBsecrange]{PaperI} that \cite[Definition~\OBdata]{PaperI}
names. Then $\Gamma_D$ is generated by $d_Dd_2$, $d_Rd_2$ and
$d_2'$.
\end{lemma}

\begin{proof}
The proof computes the $r$-sequence of Abhyankar of the expansion
\cite[(\OBpuiseux)]{PaperI} of $D$ at infinity with respect to $-r''$, which generates
$-\Gamma_D$ by the Abhyankar--Moh semigroup theorem \cite[(7.2)]{AbhyankarMoh1973} in the form of
\cite[Lemma~(11.14)\,(iv) and Definitions~(6.4)--(6.12)]{Abhyankar1977} \textup{(}see also
\cite{Sathaye1983}\textup{)}. Let $(u',v')$ be the coordinates of the range used in
\cite[\S\OBsecrange]{PaperI}, let $r''$ and $r'$ be the orders of the poles of $u'$ and $v'$ on
the place of $D$ at infinity, and let $h_2$ be as in \cite[Definition~\OBpairs]{PaperI}. By
\cite[Lemmas~\OBfirststage\ and~\OBsecondstage]{PaperI}, we have
$\{r',r''\}=\{d_Rd_2,d_Dd_2\}$, $\gcd(r',r'')=d_2$ and $d_Q=h_2-(r''-r')$. Let $\tau$ be a local
parameter of the place with $u'=\tau^{-r''}$. Then the least exponent of $v'$ in $\tau$ is $-r'$,
and, as $d_2$ divides $r''$, the least exponent of $v'$ in $\tau$ that $d_2$ does not divide is
$h_2-r''$. So the $m$-sequence is $\mathsf m_0=-r''$, $\mathsf m_1=-r'$,
$\mathsf m_2=h_2-r''$.
The sequence of the greatest common divisors, Abhyankar's $d$-sequence, is $\mathsf e_1=r''$,
$\mathsf e_2=d_2$ and $\mathsf e_3=\gcd(d_2,h_2)=1$. The $r$-sequence is $\mathsf r_0=-r''$,
$\mathsf r_1=-r'$ and
\begin{align*}
  \mathsf r_2&=\frac{\mathsf m_1\mathsf e_1+(\mathsf m_2-\mathsf m_1)\mathsf e_2}{\mathsf e_2}
  =-\frac{r'r''}{d_2}+h_2-(r''-r')\\
  &=-(d_Rd_Dd_2-d_Q)=-d_2' ,
\end{align*}
by the relation $d_2'=d_Rd_Dd_2-d_Q$ of \cite[(\OBeqnine)]{PaperI}. These lemmas and this relation are
stated for a branch curve, but their proofs use only the curve $D$.
\end{proof}

\begin{corollary}\label{cor:cusps}
Let $F$ be an Orevkov map, let $N$, $n$, $d_H$ be in its numerical data, and let
$\Gamma_D$ be the semigroup at infinity of its branch curve $D$. Then $(N,n,d_H,\Gamma_D)$ is none
of the three quadruples of \cref{thm:cusps}. In particular, $(N,n,d_H;d_R,d_D,d_2',d_2)$ is none of
\[
  (16,5,3;2,3,5,3),\qquad(21,5,2;3,2,7,4),\qquad(22,10,1;2,3,3,2) .
\]
\end{corollary}

\begin{proof}
We may assume that $(N,n,d_H)$ is one of $(16,5,3)$, $(21,5,2)$, $(22,10,1)$. Then $m=1$. Indeed,
by (Sh2), (Or12) and (Or15) of \cite{PaperI}, by \cite[(\OBclosed)]{PaperI} and by
\cite[Lemma~\OBpositive]{PaperI},
\[
  N=n_1m_1\ge m_1=k_Rd_R=-d_\infty m\,\iota_D\iota_2d_R\ge2m(d_H+n) ,
\]
and $2(d_H+n)$ is $16$, $14$ and $22$ in the three cases. So $m\le N/(2(d_H+n))<2$.
By \cref{lem:class-H}, $F$ satisfies $(\mathrm{Cpt})$ with the same $n$ and $d_H$, and the curve $D$
of \cref{def:H} is the branch curve. The first statement is \cref{thm:cusps}. By
\cref{lem:semigroup}, the four numbers $(d_R,d_D,d_2',d_2)$ listed give the semigroups
$\sg{6,9,5}$, $\sg{8,12,7}$ and $\sg{4,6,3}$, which gives the second.
\end{proof}

\begin{proof}[Proof of \cref{thm:local}]
This is the first statement of \cref{cor:cusps}.
\end{proof}

Guccione, Guccione, Horruitiner and Valqui split the Keller maps with the degrees $(72,108)$ into
the cases $A_0=(8,28)$ and $A_0=(9,27)$, where $A_0$ is a corner of the Newton polygons
divided by an integer \cite[\S2]{GGHV}. The following proposition shows that an
Orevkov map with the numerical data $(21,5,2;3,2,7,4)$ would not be in the case $A_0=(9,27)$.

\begin{proposition}[The two cases of the degrees $(72,108)$]\label{prop:gghv-case}
Let $F=(P,Q)$ be an Orevkov map with the numerical data $(21,5,2;3,2,7,4)$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:gghv-case:a} Let $P$ have two points at infinity in some polynomial coordinates of
the domain. Then the closure of a general fiber of $P$ in the projective plane $\PPd\supset\Cd$
of these coordinates meets the line at infinity $\tl$ of $\PPd$ in these two points, with the local intersection
numbers $56$ and $16$.
\item\label{prop:gghv-case:b} Let the components of $F$ have the degrees $72$ and $108$ in some
polynomial coordinates of the domain and affine coordinates of the range, as in the setting of
\cite[\S2]{GGHV}. Then, in these coordinates, the component of degree $72$ does not have the
Newton polygon with the corners $2\cdot\{(0,0),(1,0),(9,24),(9,27),(0,9)\}$. This is the Newton polygon of the case
$A_0=(9,27)$ in the proof of \cite[Proposition~4.1]{GGHV}.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{prop:gghv-case:a} In the coordinates of the statement, where $P$ has two points at
infinity, we have $\deg P=72$ and $\deg Q=108$ \cite[Proposition~\OBdegrees]{PaperI}. We use the notation of
\cite[\S\PBsecline]{PaperIV}, with the curves $\tL_1$, $\tL_2$, $\tD$ and $\tl$ there. As in the proof of \cref{cor:cusps}, $m=1$. With $N=21$, $n=5$, $d_H=2$,
$d_R=3$, $d_D=2$ and $d_2=4$, the relations of \cite[Proposition~\OBrelations]{PaperI} and \cite[(\OBclosed)]{PaperI} give $k_R=7$,
$\tilde d_D=d_D=2$ and $\tilde d_2=d_2=4$. On the compactification $Y$ of the
same subsection, the two branches of the boundary at $\tl$ are contracted to the two points at
infinity. The chain $\tilde\gamma^0_D$ of that paper, a twig at $\tL_1$ of determinant $\tilde d_D=2$, is not
empty, so Lemma~\PBplaces{} there applies. Consider the minimal compactification $\hX$ and the
$k_R$ twigs of determinant $1$ at the points of $\tL_1$ over $p_R$.
The \emph{end curve} of such a twig is its curve farthest from $\tL_1$. %
We apply Steps~2 and~3 of the proof
of that lemma to $P$, as in its last paragraph. So the closure of the fiber meets the boundary of $\hX$ only in one point of the end
curve of each of these twigs and in $m\,d_Dd_2$ points of $\tD$. It meets these curves transversally, at points that lie on
no other boundary curve. For a general fiber, the same holds on $Y$, which is isomorphic to $\hX$
outside the chain between $\tL_2$ and $\tD$ of its boundary $\partial Y=Y\setminus\Cd$
\cite[\S\PBsecline]{PaperIV}. The twigs lie in the branch at $\tl$ that contains $\tL_2$, and $\tD$ lies in
the other branch.
The \emph{dual} $\tl^*$ of $\tl$ in
$\partial Y$ is the divisor supported on $\partial Y$ whose intersection number with $\tl$ is $1$
and with the other components of $\partial Y$ is $0$. The surface $Y$ is regular with respect to
the coordinates, that is, the identity of $\Cd$ extends to a morphism $Y\to\PPd$, and
$\det\partial Y=-1$. Hence the pull-back of the
line at infinity $\tl$ of $\PPd$ is $\tl^*$, as in the proof of
\cite[Lemma~\PBline]{PaperIV}. Its coefficient at $\tD$ is $d_H$ \cite[Lemma~\PBline]{PaperIV}. At the end curve of one of
the twigs, it is $\tilde d_D\tilde d_2$, as at $\tL_1$. Indeed, the path from this curve to $\tl$ is the
path from $\tL_1$ to $\tl$ together with the twig, and the twig has determinant $1$. So the argument
of \cite[Lemma~\PBline]{PaperIV} gives the same product of determinants. Hence the local
intersection numbers at the two points are $k_R\tilde d_D\tilde d_2=56$ and $m\,d_Dd_2\cdot d_H=16$.

\ref{prop:gghv-case:b} In every system of polynomial coordinates, $\deg P:\deg Q=d_D:d_R=2:3$
\cite[Corollary~\OBdegreeratio]{PaperI}. Suppose that, in some polynomial coordinates, an affine
change of the coordinates of the range turns $F$ into a map whose components have the degrees
$72$ and $108$ and whose component of degree $72$ has the given Newton polygon. Each component is
a linear combination of $P$, $Q$ and $1$, and the coefficient of $Q$ is not $0$ in at least one
of them, because the change is invertible. As $\deg P<\deg Q$, a combination in which this coefficient is not $0$ has the degree
$\deg Q$, and the other combinations have a degree at most $\deg P$. So $\deg Q=108$. The
component of degree $72$ has a degree less than $\deg Q$, so its coefficient of $Q$ is $0$. It is
not constant, so its coefficient of $P$ is not $0$, and its fibers are those of $P$. Its only monomial
of degree $72$ has the exponents $(18,54)$. So $P$ has two points at infinity in these coordinates,
where the closure of a general fiber meets the line at infinity with the multiplicities $18$ and
$54$. This contradicts \ref{prop:gghv-case:a}.
\end{proof}

In the case $A_0=(8,28)$, the corresponding monomial of the proof of \cite[Proposition~4.3]{GGHV}
has the exponents $2\cdot(8,28)=(16,56)$, in agreement with
\cref{prop:gghv-case}\ref{prop:gghv-case:a}.
\section{Borisov's First Framework}\label{sec:borisov}

This section shows that a map of Borisov's First Framework satisfies $(\mathrm{Cpt})$ with the first
quadruple of \cref{thm:cusps}, which proves \cref{cor:borisov}.

In \cite{Borisov2019}, Borisov studies a Keller map $F$ through
smooth compactifications $Z\supset\Cd$ of the domain and $X_{\mathrm B}\supset\Cr$ of the range,
obtained from $\PPd$ and $\PPr$ by blow-ups at infinity, such that $F$ extends to a morphism
$g\colon Z\to X_{\mathrm B}$. He writes $Y$ for $X_{\mathrm B}$ and $\phi$ for $g$. In his terms \cite[\S1]{Borisov2019}, a boundary curve $\Upsilon$ of $Z$
is of \emph{type~$3$} if $g(\Upsilon)$ is a curve that meets $\Cr$, and of \emph{type~$4$} if $g(\Upsilon)$ is
a point of $\Cr$. The curves of types~$1$ and $2$ are mapped into the boundary of $X_{\mathrm B}$.
On $Z$ or on $X_{\mathrm B}$, write the sum of the canonical class and of the components of the
boundary in the basis of the Picard group formed by these components. The \emph{label}
$\lambda_\Delta$ of a component $\Delta$ of the boundary is its coefficient in this sum
\cite[\S2, Definition]{Borisov2019}. Borisov writes $\bar K$ for this sum and calls $\lambda_\Delta$ the $\bar K$ label. If a component
$\Delta$ of the boundary has $\lambda_\Delta\ne0$, then
\begin{equation}\label{eq:borisov-label}
  -\Delta^2=\Bigl(2+\sum_{\Delta'}(\lambda_{\Delta'}-1)\Bigr)\Big/\lambda_\Delta ,
\end{equation}
where $\Delta'$ runs over the other components of the boundary that meet $\Delta$, by the
adjunction formula \cite[\S2]{Borisov2019}. A \emph{framework} is a combinatorial
description of such a $g$, namely the graphs of the boundaries of $X_{\mathrm B}$ and $Z$ with the
labels, and the maps $g_*$ and $g^*$ on the components of the boundaries. The \emph{First Framework} is the one of
\cite[\S\S2--3]{Borisov2019}.

The boundaries of $Z$ and $X_{\mathrm B}$ are trees of smooth rational curves.

\begin{proposition}\label{prop:borisov}
Let $F$ be a Keller map with compactifications $g\colon Z\to X_{\mathrm B}$ as in the First Framework of
\cite[\S\S2--3]{Borisov2019}. Then $F$ satisfies $(\mathrm{Cpt})$ with $Z$ and the morphism
$Z\to X_{\mathrm B}\to\PPr$. The invariants of $F$ are $(16,5,3,\sg{6,9,5})$.
\end{proposition}

\begin{proof}
Borisov's \emph{long branch} \cite[\S2]{Borisov2019} is the branch
\textup{(}\cref{subsec:notation}\textup{)} of the boundary of $Z$ that ends with the curve of type~$4$, and $\Upsilon_i$ is its curve with the label $i$ \textup{(}his $E_i$\textup{)}. The long branch is
mapped into a branch of the boundary of $X_{\mathrm B}$. We write $G_{-1}$ and $G_0$ for the curves of that branch
with the labels $-1$ and $0$ \textup{(}his $F_{-1}$ and $F_0$\textup{)}.

\emph{(1) The degree.} The boundary of $Z$ has simple normal crossings, and $Z_\infty$ consists of
the curves of types~$1$ and $2$. By the general description of the map $g$ in
\cite[\S2]{Borisov2019}, the generic degree of $g$ is $16$, so $N=16$. By the same description,
exactly two boundary curves are of type~$3$ or $4$, namely the curve $C_2=\Upsilon_5$, of type~$3$, and
the curve $C_1=\Upsilon_2$, of type~$4$.

\emph{(2) Condition \ref{H1}.} By \cite[Fig.~13]{Borisov2019}, the long branch ends with the
chain of curves with the labels $\dots,0,1,3,5,2$. So $C_1,C_2$ is a linear chain, and only
$C_2$ meets $Z_\infty$, transversally at its point $z$ on $\Upsilon_3$. As $C_1$ meets only $C_2$,
\eqref{eq:borisov-label} gives $C_1^2=-(2+(5-1))/2=-3$. This is \ref{H1} with $k=2$ and $d_H=3$.

\emph{(3) The index $n$.} By the adjunction formula for Keller maps of \cite[\S1]{Borisov2019},
the label of a curve of type~$3$ is the ramification index of $g$ along it. So $n=5$. In
Borisov's notation, the formula reads $\bar K_W=\rho^*(\bar K_Y)+\bar R$. Here, $\rho\colon W\to Y$
is the finite part of the Stein factorization of his $\phi$, and $\bar R$ is the sum of the
images in $W$ of the curves of type~$3$, each with its ramification index as coefficient.
Let $\tau\colon Z\to W$ be the other factor, so that $g=\rho\circ\tau$. As $\tau_*\bar K_Z=\bar K_W$,
the divisor $\bar K_Z-\tau^*\bar K_W$ is supported on the curves that $\tau$ contracts, which are
of types~$2$ and~$4$, and $\rho^*(\bar K_Y)$ is supported on the images of the curves of type~$1$.
So the coefficient of a curve of type~$3$ in $\bar K_Z$, its label, is its coefficient in $\bar R$.

\emph{(4) Condition \ref{H2}.} The curves $\Upsilon_1$ and $\Upsilon_3$ are mapped to a point $p$ of $G_0$,
and $g(C_2)$ passes through $p$ \cite[\S2, General description]{Borisov2019}.
By (2), $z$ is the only point of $C_2$ on $Z_\infty$, hence over $p$. The long branch is mapped to the branch of $X_{\mathrm B}$ that ends with $G_0$ with
degree $5$. On the long branch, $g^*(G_0)=5\Upsilon_0+(2\Upsilon_{-1}+\Upsilon_{-3})+(2\Upsilon_1+\Upsilon_3)$ and $g_*(\Upsilon_0)=G_0$
\cite[formulas under Fig.~13]{Borisov2019}, so $\Upsilon_0$ is the only curve near $\Upsilon_1\cup \Upsilon_3$ that is
mapped onto $G_0$, with ramification index $5$ and degree $1$. So the component of the preimage
of a small neighborhood of $p$ that contains $z$ has degree $5$ over it. As the ramification index along $C_2$ is $5$ by (3), the
map $C_2\to g(C_2)$ has local degree $1$ at $z$. As $z$ is the only point of $C_2$ over $p$,
this map has degree $1$. This is \ref{H2}.

\emph{(5) The semigroup.} By \cref{def:H} and (2), (4), the curve $g(C_2)$ is the closure of the
branch curve $D$ in $X_{\mathrm B}$, and we write $D$ for it. By the projection formula and (4),
$D\cdot G=C_2\cdot g^*G$ for every component $G$ of the boundary of $X_{\mathrm B}$. The only curve of $Z_\infty$ that
meets $C_2$ is $\Upsilon_3$. It occurs in $g^*(G_0)$ with the coefficient $1$ (see (4)), and in no other
$g^*G$, because $p$ does not lie on $G_{-1}$ \textup{(}the
formula for $\phi^*(F_{-1})$ under \cite[Fig.~13]{Borisov2019}\textup{)}. So $D$ meets the
boundary of $X_{\mathrm B}$ in one point of $G_0$, transversally.
We number the components of the boundary of $X_{\mathrm B}$ as Borisov does,
in the order of their construction \cite[Fig.~3]{Borisov2019}. The curve~$1$ is the line at
infinity $l$. The curves $G_{-1}$ and $G_0$ are the curves $12$ and $13$, the last two created, by a
blow-up at a point of the curve~$11$ and a blow-up at a point of the curve~$12$. Contracting
$G_0$ and then $G_{-1}$ gives a surface $X'$ in which $D$ meets the boundary $L'$ in one
point of the curve~$11$, transversally. The boundary $L'$ is the chain $2,3,4,5,6,7,8,11,10,9$
with the curve~$1$ attached to the curve~$4$. By \eqref{eq:borisov-label} and \cite[Fig.~3]{Borisov2019}
for the curve~$9$, the curve~$8$ has self-intersection $-4$, the curve~$11$ has self-intersection
$-1$ after the two contractions, and the other curves have self-intersection $-2$. So the two
twigs of $L'$ at the curve~$4$, the curve~$1$ and the chain $3,2$, have the determinants $2$
and $3$. The chain $5,6,7,8$ between the curves~$4$ and~$11$ has the determinant $13$, and the twig
$10,9$ at the curve~$11$ has the determinant $3$.

As $D$ meets $L'$ in one point, transversally, $D$ has one place at infinity. The surface
$X'$ is the surface $X$ of $D$ \cite[\S\OBsecrange]{PaperI}, whose construction makes sense for
every curve with one place at infinity. The surface $X$ is obtained from $\PPr$ by blowing up points over $p_\infty$, as long as
there is one at which the total transform of $l$ and the proper transform of
$D$ do not have normal crossings. This follows as in the proof of
\cite[Lemma~\OBsecondstage\,(b)]{PaperI}, which uses only that every center is such a point. The surface $X'$ is obtained by blow-ups over $p_\infty$, and $L'\cup D$
has normal crossings.
By the same argument, $X'\to\PPr$ factors through $X$, and $X'\to X$ is a composition of
blow-ups at points of the boundary. Blowing up a point of a divisor with normal crossings gives
one again. If $X'\to X$ were not an isomorphism, its last exceptional curve would be a
$(-1)$-curve of $L'$ that meets at most two other curves of $L'\cup D$. The only
$(-1)$-curve of $L'$ is the curve~$11$, and it meets three, the curves~$8$ and~$10$ and $D$.
So $X'=X$.

Write $\Xi_i$ for the curve~$i$, so that $\Xi_1=l$ and $\Xi_2$ is the exceptional curve of the first
blow-up at $p_\infty$, and let $\sigma\colon X\to\PPr$ be the composition of the blow-ups. The
divisor $\sigma^*l$ has the coefficient $1$ at $\Xi_1$ and satisfies $\sigma^*l\cdot \Xi_i=0$ for
$i\ge2$. With the self-intersections above,
\[
  \sigma^*l=\Xi_1+\Xi_2+2\Xi_3+3(\Xi_4+\dots+\Xi_9)+6\Xi_{10}+9\Xi_{11} .
\]
For $c\in\C$, the closure $\ell_c$ of the line $\{v'=c\}$ passes through $p_\infty$ with a tangent
other than $l$, so its proper transform $\ell_c'$ meets $\Xi_2$ in a point that is not on the other
curves. No later center lies on $\ell_c'$, because the only later center on $\Xi_2$ is the point
$\Xi_2\cap l$. The same rule gives $\sigma^*\ell_c=\ell_c'+\Xi_2+\dots+\Xi_9+2\Xi_{10}+3\Xi_{11}$. As $D$
meets $L$ only in a point of $\Xi_{11}$, transversally, we get $r''=\deg D=D\cdot\sigma^*l=9$
and $r'=D\cdot \ell_c'=D\cdot\sigma^*\ell_c-3=6$. These are also the orders of the poles of
Borisov's coordinates along the curves~$11$--$13$ \cite[\S3]{Borisov2019}.
So $\gcd(r',r'')=3$, a prime, and the exponent $h_2$ of \cite[Definition~\OBpairs]{PaperI}, not
divisible by $3$ by its definition, is prime to $3$. Hence $D$ has two characteristic pairs at
infinity \cite[Definition~\OBpairs]{PaperI}. By
\cite[Proposition~\OBrange]{PaperI}, the curves of valency at least $3$ in the dual graph of
$L\cup D$, the curves~$4$ and~$11$, are $L_1$ and $L_2$.
Hence $d_R=2$, $d_D=3$, $d_Q=13$ and $d_2=3$, and $d_2'=d_Rd_Dd_2-d_Q=5$ by
\cite[(\OBeqnine)]{PaperI}. By \cref{lem:semigroup}, $\Gamma_D=\sg{d_Dd_2,d_Rd_2,d_2'}=\sg{9,6,5}$, which is $\sg{6,9,5}$.
\end{proof}

\begin{proof}[Proof of \cref{cor:borisov}]
By \cref{prop:borisov}, a map of the First Framework satisfies $(\mathrm{Cpt})$ with the invariants
$(16,5,3,\sg{6,9,5})$, which \cref{thm:cusps} excludes.
\end{proof}
\section{Global formulas}\label{sec:global}

This section gives the relations between the local degrees, the $\delta$-invariants and the
links at the points of $R$ that hold for every map with $(\mathrm{Cpt})$.

For $\zeta\in T$, let $\mu_\zeta$ be the local degree of $\pi$ at $\zeta$. As $\pi$ is a local isomorphism on
$\Cd$, $\mu_\zeta>1$ only for $\zeta\in R$. For $\zeta\in R$, we have $\mu_\zeta\ge n$, with equality outside a
finite set. Indeed, $\pi$ has the form $(\tilde\xi,\tilde\eta)\mapsto(\tilde\xi,\tilde\eta^n)$ with $R=\{\tilde\eta=0\}$ at the general
points of $R$. And $\mu_\zeta$ is at least the sum of the local degrees at the points near $\zeta$ over a
point near $\pi(\zeta)$. We call $\mu_\zeta-n$ the \emph{excess} at $\zeta$, and $N-1-n$ the \emph{total excess}. For
$\zeta\in R$, let $B_\zeta=\pi(R,\zeta)$ be the image of the germ of $R$ at $\zeta$.

\begin{lemma}\label{lem:global}
Let $F$ satisfy $(\mathrm{Cpt})$, with invariants $(N,n,d_H,\Gamma_D)$. If $k\ge2$, let $\zeta_0\in R$ be
the image of the chain $H$ of \cref{def:H}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:global:a} The excesses add up to the total excess:
$\displaystyle\sum_{\zeta\in R}(\mu_\zeta-n)=N-1-n$.
\item\label{lem:global:b} The $\delta$-invariants satisfy
$\displaystyle\sum_{\zeta\in R}\delta(B_\zeta)\le\#(\mathbb N\setminus\Gamma_D)$.
The numbers of gaps of $\sg{6,9,5}$, $\sg{8,12,7}$, $\sg{4,6,3}$ are $7$, $13$, $3$.
\item\label{lem:global:c} For every $\zeta\in R$, the link of $(T,\zeta)$ is a lens space
\textup{(}possibly the sphere\textup{)}, and the exterior of $R$ in it is a solid torus. The first
homology group of the link has order $d_H$ for $\zeta=\zeta_0$ and $1$ otherwise.
\item\label{lem:global:d} The surface $T$ has at most one singular point on $R$, the point $\zeta_0$,
and $T$ is smooth if $d_H=1$. The curve $R$ is smooth outside $\zeta_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:global:a} Stratify $\Cr$ so that $\pi$ is a covering over each stratum. The additivity of
the Euler characteristic over the strata gives
$\chi(T)=N\chi(\Cr)-\int_T(\mu_\zeta-1)\,d\chi=N-\bigl((n-1)\chi(R)+\sum_{\zeta\in R}(\mu_\zeta-n)\bigr)$,
and $\chi(T)=\chi(\Cd)+\chi(R)=2$, $\chi(R)=1$. So $N-(n-1)-\sum_{\zeta\in R}(\mu_\zeta-n)=2$, which is
\ref{lem:global:a}.

\ref{lem:global:b} Let $\varphi$ be as in \cref{def:H}. The ring $\C[t]$ is the normalization
of the coordinate ring $\C[\varphi_1,\varphi_2]$ of $D$. So the sum of the $\delta$-invariants of
the singular points of $D$ is the dimension of $\C[t]/\C[\varphi_1,\varphi_2]$
\cite[Chapter~IV, Exercise~1.8]{Hartshorne1977}. The degrees of the non-zero elements of
$\C[\varphi_1,\varphi_2]$ are the elements of $\Gamma_D$, so the powers $t^j$ with
$j\notin\Gamma_D$ form a basis of the quotient, and its dimension is the number of gaps of
$\Gamma_D$.
By \ref{H2}, the normalization of $R$ is that of $D$. It is bijective because $R$ is
homeomorphic to $\C$, and the local branches of $D$ correspond to its points. So the $B_\zeta$ are
local branches of $D$, different for different $\zeta$. The $\delta$-invariant of a point of $D$ is at least the sum of those of its
local branches. The gaps are $1,\dots,4,7,8,13$ for $\sg{6,9,5}$,
$1,\dots,6,9,10,11,13,17,18,25$ for $\sg{8,12,7}$, and $1,2,5$ for $\sg{4,6,3}$.

\ref{lem:global:c}, \ref{lem:global:d} The boundary $Z\setminus\Cd$ is a tree of smooth rational
curves \textup{(}\cref{sec:setting}\textup{)}. Outside $\zeta_0$, the surface $T$ is isomorphic to
$Z\setminus(Z_\infty\cup H)$, so $T$ and $R$ are smooth there, and the link of $(T,\zeta)$ is the
sphere, in which $R$ is unknotted. The chain
$H$ is mapped to a point by $F_Z$, so its intersection matrix is negative definite
\cite[Chapter~III, (2.1)]{BHPV}.
The link of the point $\zeta_0$ to which it is contracted is the lens space obtained by plumbing
along the chain, and the order of its first homology group is the determinant $d_H$
\cite[\S I]{Mumford1961}.

If $d_H=1$, the point $\zeta_0$ is smooth. Indeed, a chain all of whose components have self-intersection at
most $-2$ has determinant at least $2$ \cite[Lemma~\OBdet\,(e)]{PaperI}, so the
chain contains a $(-1)$-curve. Its contraction leaves a negative definite linear chain of smooth
rational curves of determinant $1$ \cite[Lemma~\OBdet\,(d)]{PaperI}, and the
chain can be contracted step by step to a smooth point by Castelnuovo's criterion
\cite[Chapter~V, Theorem~5.7]{Hartshorne1977}. If $d_H>1$, the point $\zeta_0$ is singular,
because the link of a smooth point is the sphere. Hence $d_H$ is the order of the first
homology group of the link of the singular point of $T$ on $R$ if there is one, and $d_H=1$
otherwise.

In the link of $(T,\zeta_0)$, $R$ is the boundary of a disc transversal to the end curve $C_{k-1}$ of the chain.
Its exterior is a solid torus, a neighborhood of the core of the solid torus at the other end of
the plumbing. If $d_H=1$, the curve $R$ is smooth at $\zeta_0$, because a curve that meets the end of
the chain transversally remains smooth when $(-1)$-curves are contracted successively.
\end{proof}

By \ref{lem:global:c} and \ref{lem:global:d}, $d_H$ is determined by the singularities of $T$
along $R$. So the invariants of $(\mathrm{Cpt})$ depend only on $F$, not on the compactification $Z$.

\section{Local models}\label{sec:models}

This section describes the germ of $\pi$ at a point of $R$ over a cusp by finitely many numbers.
For coprime integers $2\le\alpha<\beta$, a \emph{cusp $(\alpha,\beta)$} is a germ of a plane curve
that is topologically equivalent to the germ of $\{u^\alpha=v^\beta\}$ at the origin. A point
$\zeta\in R$ lies over a cusp if $B_\zeta$ is a cusp.

Let $\zeta\in R$. The germ $\pi\colon(T,\zeta)\to(\Cr,\pi(\zeta))$ is a finite morphism of degree $\mu_\zeta$,
unramified outside $R$, and its branch locus is $B_\zeta$.
\begin{definition}\label{def:local-model}
Let $n\ge2$, and let $2\le\alpha<\beta$ be coprime integers. A \emph{numerical local model over
the cusp $(\alpha,\beta)$ for $n$} consists of positive integers $\iota_b$, $m_b$, $m_f$ and, for
each $c\in\{\alpha,\beta\}$, a finite list of divisors $\iota<c$ of $c$. The entries of the
lists are the \emph{special points over $c$}, with the ramification index $\iota$ and the
\emph{fiber multiplicity} $c/\iota$. The \emph{points over $c$} are the special points over $c$ and
further points of index $c$, and the indices of the points over $c$ add up to $m_b$. We require
that $2\le \iota_b\le m_b$, that $\iota_b$ divides $n$ and $m_f=n/\iota_b$, so that $\iota_b=n$ and $m_f=1$ if $n$
is prime, that $\gcd(c/\iota,m_f)=1$ for every special point, and that the following
conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}, ref=\textup{(\roman*)}]
\item\label{def:local-model:i} the numbers of the points over $\alpha$ and over $\beta$ add up to
$\iota_b+1$;
\item\label{def:local-model:ii} the number of the special points, plus $1$ if $\iota_b<n$, is at most $2$;
\item\label{def:local-model:iii} the number $p$, the product of $m_b/(m_f\,\alpha\beta)$, of the
fiber multiplicities of the special points and, if $\iota_b<n$, of $n/\iota_b$, is an integer.
\end{enumerate}
The \emph{local degree} of the model is $\mu=m_bm_f$.
\end{definition}

The numbers $m_b$ and $m_f$ are the degrees, on the bases and on a regular fiber, of the induced
fiber-preserving map of Seifert fibered spaces over the sphere. The points over $c$
are the points of the base over a cone point of order $c$, with their ramification indices.
The conditions are necessary for a germ of $\pi$ \textup{(}\cref{lem:models}\textup{)} but not sufficient,
since a germ of $\pi$ with $\iota_b=n$ has at most one special point by \ref{lem:models:iv},
and some models with $\iota_b=n$ have two.
A numerical local model need not be the germ of $\pi$ at a point of $R$ for any Keller map $F$
that satisfies $(\mathrm{Cpt})$.

\begin{lemma}\label{lem:models}
Let $F$ satisfy $(\mathrm{Cpt})$ and $\zeta\in R$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:models:a} If $B_\zeta$ is smooth, then $\mu_\zeta=n$ and $T$ is smooth at $\zeta$. Hence
$B_\zeta$ is singular if $\mu_\zeta>n$, or if $\zeta=\zeta_0$ and $d_H>1$.
\item\label{lem:models:b} Let $B_\zeta$ be topologically equivalent to $\{u^\alpha=v^\beta\}$ with
$2\le\alpha<\beta$ coprime. Then $\delta(B_\zeta)=(\alpha-1)(\beta-1)/2$. The link of $(T,\zeta)$ is a
Seifert fibered space over the sphere with at most two exceptional fibers. Its map to the sphere
$S^3$ preserves the fibers of the Seifert fibration of $S^3$ in which the torus knot $\mathcal K$
of type $(\alpha,\beta)$ is a regular fiber. Let $m_b$ be the degree of the map of the bases and
$m_f$ the degree on a regular fiber, and let $\iota_b$ be the ramification index of the map of the
bases at the point of $R$. For $c\in\{\alpha,\beta\}$, let the special points over $c$ be the
points of the base over the cone point of order $c$ whose ramification index $\iota$ is less
than $c$. Then these numbers form a numerical local model over the cusp $(\alpha,\beta)$ for $n$
with the local degree $\mu_\zeta$ \textup{(}\cref{def:local-model}\textup{)}. A special point over
$c$ with index $\iota$ is an exceptional fiber of multiplicity $c/\iota$ of the link, and
the exceptional fibers of the link are the special points and, if $\iota_b<n$, the curve $R$. The
order $p_\zeta$ of the first homology group of the link is the order $p$ of the model, and it equals
$d_H$ for $\zeta=\zeta_0$ and $1$ otherwise. Moreover, the model satisfies the following condition, which
is not part of \cref{def:local-model}.
\begin{enumerate}[label=\textup{($\dagger$)}, ref=\textup{($\dagger$)}]
\item\label{lem:models:iv} If $\iota_b=n$, there is at most one special point.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:models:a} The complement of $B_\zeta$ in a small ball has fundamental group $\Z$. As $T$ is
normal, $(T,\zeta)\setminus R$ is connected, so the covering is cyclic, given by a
$\mu_\zeta$-th root of an equation of $B_\zeta$, because a normal finite covering is determined by its
restriction to the complement of $B_\zeta$ \cite[Expos\'e~XII, Th\'eor\`eme~5.4]{SGA1}. Then the ramification index along $R$ is $\mu_\zeta$, so
$\mu_\zeta=n$, and $T$ is smooth at $\zeta$.
By \cref{lem:global}\ref{lem:global:c}, the link of $(T,\zeta_0)$ has a first homology group of
order $d_H$, whereas a smooth point has the sphere as its link. So $T$ is singular at $\zeta_0$ if
$d_H>1$, and then $B_{\zeta_0}$ is singular by the first sentence of \ref{lem:models:a}.

\ref{lem:models:b} On a small sphere $S^3$ around $\pi(\zeta)$, the preimage of the sphere in a small
neighborhood of $\zeta$ is the link of $(T,\zeta)$, and the map from it is a covering of degree $\mu_\zeta$ branched along $\mathcal K$. The components over $\mathcal K$ are $R$,
with ramification index $n$ and of degree $1$ over $\mathcal K$ by \ref{H2}, and unramified
components. The sphere is Seifert fibered over the sphere with two cone points of orders $\alpha$,
$\beta$, and $\mathcal K$ is a regular fiber \cite[\S4]{Scott1983}. A finite covering of the exterior of $\mathcal K$
inherits a Seifert fibration \cite[Lemma~8.1]{JankinsNeumann1983}. The meridians of the solid tori that are glued in are mapped to
multiples of the meridian of $\mathcal K$, not to multiples of the fiber. So the link of $(T,\zeta)$
is Seifert fibered over a closed orientable surface. By \cref{lem:global}\ref{lem:global:c}, it is
a lens space. Hence the base is a sphere and there are at most two exceptional fibers
\cite[\S4]{Scott1983}. Indeed,
the fundamental group of the link maps onto the orbifold fundamental group of the base, which is
not cyclic if the genus is positive or there are at least three cone points.

\emph{Near $R$.} Let $(\mathfrak m,\mathfrak f)$ be the basis of the first homology group of the
boundary of a tubular neighborhood of $\mathcal K$ formed by a meridian and a regular fiber. The
sublattice of finite index that corresponds to the torus around $R$ contains $n\,\mathfrak m$ as
a primitive element. The coefficient of $\mathfrak f$ in a second generator is the degree of
$R\to\mathcal K$, which is $1$ by \ref{H2}. So the sublattice is
$\langle n\,\mathfrak m,\ j\,\mathfrak m+\mathfrak f\rangle$ with $0\le j<n$. The ramification
index on the base is $\iota_b=\gcd(n,j)$ \textup{(}$\iota_b=n$ if $j=0$\textup{)}, and $R$ is a fiber of
multiplicity $n/\iota_b$ of the link. The degree on the fiber is $m_f=n/\iota_b$.
Indeed, $k\,\mathfrak f$ lies in the sublattice if and only if $n$ divides $kj$. So a regular fiber of
the link is mapped onto a regular fiber with the degree $n/\gcd(n,j)$, and the index on the base is
the degree $n$ of the covering of the torus divided by this degree. In the sublattice,
$(n/\iota_b)\,\mathfrak f=(n/\iota_b)(j\,\mathfrak m+\mathfrak f)-(j/\iota_b)\,n\,\mathfrak m$, and
$n\,\mathfrak m$ is the meridian of the solid torus around $R$, which gives the multiplicity
$n/\iota_b$ of $R$. The other components over a tubular neighborhood of $\mathcal K$ are
unramified. For such a component of degree $d$ over $\mathcal K$, the meridian lifts, so the
sublattice is $\langle\mathfrak m,\ d\,\mathfrak f\rangle$. A regular fiber is then mapped with the
degree $d$, so $d=m_f$, and the core is a regular fiber over a point of index $1$ of the base.

\emph{The points over the cone points.} Let $c\in\{\alpha,\beta\}$, let $V\subset S^3$ be a
fibered solid torus around the exceptional fiber over the cone point of order $c$, disjoint from
$\mathcal K$, and let $\tilde V$ be a component of its preimage in the link of $(T,\zeta)$. Then $\tilde V\to V$ is an unbranched
covering of some degree $m_V$, and $\tilde V$ is a solid torus. In the basis
$(\mathfrak m_c,\mathfrak l_c)$ of the first homology group of $\partial V$ formed by a meridian
and a longitude, a regular fiber is a primitive class with the coordinate $c$ on $\mathfrak l_c$,
and $\partial\tilde V$ corresponds to the sublattice $\langle\mathfrak m_c,m_V\mathfrak l_c\rangle$.
Let $\iota=\gcd(m_V,c)$. A regular fiber in $\partial\tilde V$ is mapped onto a regular fiber
in $\partial V$ with the degree $m_V/\iota$, and this degree is $m_f$. So the
ramification index of the map of the bases at the point under $\tilde V$ is $m_V/m_f=\iota$, a
divisor of $c$. In $\tilde V$, a regular fiber is homologous to $m_fc/m_V=c/\iota$ times the
core, so the core is a fiber of multiplicity $c/\iota$, and
$\gcd(c/\iota,m_f)=\gcd(c/\iota,m_V/\iota)=1$. The indices of the points over the
cone point of order $c$ add up to $m_b$, and those of the points that are not special are $c$.
So they are the points over $c$ in the sense of \cref{def:local-model}. The point of $R$ has the
index $\iota_b\le m_b$.

\emph{The case $\iota_b=1$ does not occur.} First, $n\ge2$. Indeed, if $n=1$, then $\pi$ is unramified in
codimension one, hence \'etale by the purity of the branch locus
\cite[Expos\'e~X, Th\'eor\`eme~3.1]{SGA1} \textup{(}$T$ is normal and $\Cr$ is smooth\textup{)}. As $\Cr$ is simply connected, $N=1$, contrary to $N\ge2$. If
$\iota_b=1$, the map of the bases is an orbifold covering of the sphere with two cone points of
orders $\alpha$, $\beta$ \textup{(}the indices over the cone points divide their orders, and it is
unramified at the point of $\mathcal K$\textup{)}. The
orbifold fundamental group of this orbifold is trivial, so $m_b=1$.
Then the link has three exceptional fibers, namely the fibers over the two cone points and the
fiber of multiplicity $n$ over $R$. Hence the link is not a lens space, contrary to \cref{lem:global}\ref{lem:global:c}.

Condition \ref{def:local-model:i} is the Riemann--Hurwitz formula
\cite[Chapter~IV, Corollary~2.4]{Hartshorne1977} for the map of the bases. Over the
point of $\mathcal K$, there are one point of index $\iota_b$ and $m_b-\iota_b$ points of index $1$, and
the base upstairs is a sphere.
Condition \ref{def:local-model:ii} holds because the link has at most two exceptional fibers, by the
first paragraph of the proof of \ref{lem:models:b}. The paragraphs \emph{Near $R$} and \emph{The
points over the cone points} show that these fibers are the special points and, if $\iota_b<n$, the
curve $R$.

\emph{Condition \ref{def:local-model:iii}.} The Euler number of the Seifert fibration of $S^3$ is
$\pm1/(\alpha\beta)$ \cite[\S4, Example]{JankinsNeumann1983}. Under a fiber-preserving map, the
Euler number is multiplied by $m_b/m_f$ \cite[Theorem~3.3]{JankinsNeumann1983}.
For a Seifert fibered space over the sphere with Euler number $\mathrm{eu}$, the order of the first
homology group is $|\mathrm{eu}|$ times the product of the multiplicities of the exceptional
fibers \cite[Corollary~6.2]{JankinsNeumann1983}.
Indeed, the group is generated by the classes of the boundaries of sections near the exceptional
fibers and the class of a regular fiber. The determinant of its relations is this product times
$\pm\mathrm{eu}$.
So the link has the Euler number $\pm m_b/(m_f\alpha\beta)$. As shown for
\ref{def:local-model:ii}, its exceptional fibers are the special points, of multiplicities
$c/\iota$, and, if $\iota_b<n$, the curve $R$, of multiplicity $n/\iota_b$. Hence
$p_\zeta$ is the number $p$ of \ref{def:local-model:iii}, which is therefore an integer. The value
of $p_\zeta$ is given by \cref{lem:global}\ref{lem:global:c}.

\emph{Condition \ref{lem:models:iv}.} If $R$ is a regular fiber, its exterior is Seifert fibered over a disc
with the special points as cone points. This is a solid torus only if there is at most one of
them.
\end{proof}

\begin{proposition}\label{prop:models-list}
The numerical local models \textup{(}\cref{def:local-model}\textup{)} over the cusps with small $(\alpha-1)(\beta-1)/2$ are the following.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:models-list:a} For $n=5$, the numerical local models over the cusps $(\alpha,\beta)$
with $(\alpha-1)(\beta-1)/2\le13$ have exactly the quadruples $(\alpha,\beta;\mu,p)$ and the
fiber multiplicities of the special points of \cref{tab:models}.
\item\label{prop:models-list:b} For $n=10$, the numerical local models over the cusps $(\alpha,\beta)$
with $(\alpha-1)(\beta-1)/2\le3$ and the order $p=1$ have $(\alpha,\beta;\mu)=(2,3;15)$ or
$(3,4;20)$.
\end{enumerate}
\end{proposition}

\begin{proof}
These are finite enumerations \textup{(}\cref{sec:computations}\textup{)}. The search is finite,
because the bound on $(\alpha-1)(\beta-1)/2$ bounds $\alpha$ and $\beta$, $\iota_b$ divides $n$, there are at
most two special points by \cref{def:local-model}\ref{def:local-model:ii}, and
\cref{def:local-model}\ref{def:local-model:i} bounds $m_b$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{lrrrl@{\qquad}lrrrl}
\toprule
cusp & $\delta$ & $\mu$ & $p$ & special & cusp & $\delta$ & $\mu$ & $p$ & special\\\midrule
$(2,3)$ & $1$ & $6$ & $4$ & $2,2$ & $(3,8)$ & $7$ & $10$ & $5$ & $3,4$\\
$(2,7)$ & $3$ & $8$ & $4$ & $7$ & $(3,8)$ & $7$ & $12$ & $1$ & $2$\\
$(2,9)$ & $4$ & $9$ & $1$ & $2$ & $(3,10)$ & $9$ & $12$ & $2$ & $5$\\
$(2,15)$ & $7$ & $8$ & $4$ & $3,5$ & $(3,11)$ & $10$ & $11$ & $3$ & $3,3$\\
$(2,21)$ & $10$ & $8$ & $12$ & $3,21$ & $(3,11)$ & $10$ & $12$ & $4$ & $11$\\
$(2,27)$ & $13$ & $9$ & $1$ & $2,3$ & $(3,13)$ & $12$ & $13$ & $1$ & $3$\\
$(3,4)$ & $3$ & $8$ & $6$ & $3,3$ & $(4,5)$ & $6$ & $10$ & $8$ & $4,4$\\
$(3,4)$ & $3$ & $9$ & $3$ & $4$ & $(4,7)$ & $9$ & $14$ & $1$ & $2$\\
$(3,5)$ & $4$ & $10$ & $2$ & $3$ & $(5,6)$ & $10$ & $12$ & $10$ & $5,5$\\
$(3,7)$ & $6$ & $9$ & $21$ & $7,7$ & $(5,6)$ & $10$ & $15$ & $1$ & $2$\\
 & & & & & $(5,7)$ & $12$ & $15$ & $3$ & $7$\\
\bottomrule
\end{tabular}
\caption{The numerical local models for $n=5$ over cusps with $\delta\le13$. The columns give the cusp
$(\alpha,\beta)$, its $\delta$-invariant, the local degree $\mu$, the order $p$ of the first
homology group of the link, and the fiber multiplicities of the special points. Condition
\ref{lem:models:iv} of \cref{lem:models}\ref{lem:models:b} is not imposed. It holds in $11$ of the $21$
rows \textup{(}those with one special point\textup{)}.}
\label{tab:models}
\end{table}

\section{Proof of \texorpdfstring{\cref{thm:cusps}}{the theorem}}\label{sec:proof}

The proof bounds the local degrees at the points of $R$ whose local branch has two characteristic pairs
by the cable lemma, and then counts the excesses.

\subsection{Local branches with two characteristic pairs}

A local branch with two characteristic pairs and a small $\delta$-invariant has a cable of the trefoil
knot as its link, and the cable lemma bounds the local degree over it.

\begin{lemma}\label{lem:two-pairs}
The semigroup of a local branch with two characteristic pairs is $\sg{\alpha_1\alpha_2,\beta_1\alpha_2,\gamma}$,
where $2\le\alpha_1<\beta_1$ are coprime, $\alpha_2\ge2$, $\gamma>\alpha_1\beta_1\alpha_2$ and
$\gcd(\gamma,\alpha_2)=1$. Its $\delta$-invariant is
$\delta=\bigl((\alpha_1-1)\beta_1\alpha_2+(\alpha_2-1)\gamma-\alpha_1\alpha_2+1\bigr)/2$. The
local branches with two characteristic pairs and $\delta\le13$ are those with the semigroups
$\sg{4,6,\gamma}$, $\gamma=13,15,\dots,23$, for which $\delta=8,\dots,13$. A local branch with at least
three characteristic pairs has $\delta\ge28$. The link of a local branch with the semigroup
$\sg{4,6,\gamma}$ is the $(2,\gamma)$-cable of the trefoil knot.
\end{lemma}

\begin{proof}
Let a local branch with $\theta$ characteristic pairs have the semigroup
$\sg{\nu_0,\dots,\nu_\theta}$, minimally generated, where $\nu_0$ is the
multiplicity. Put $e_1=\nu_0$, $e_{i+1}=\gcd(e_i,\nu_i)$ and
$\alpha_i=e_i/e_{i+1}$. Then $\alpha_i\ge2$ and $e_{\theta+1}=1$, so
$\nu_0=\alpha_1\cdots\alpha_\theta\ge2^\theta$. Moreover, $\nu_{i+1}>\alpha_i\nu_i$, and
the conductor of the semigroup is $2\delta=\sum_{i=1}^\theta(\alpha_i-1)\nu_i-\nu_0+1$
\cite[Theorem~4.3.5, (4.6), Corollary~4.3.7 and p.~85]{Wall2004}.
For $\theta=2$, put $\beta_1=\nu_1/\alpha_2$ and $\gamma=\nu_2$. This gives the first sentence of
the lemma.

The $\delta$-invariant is the sum of $\nu(\nu-1)/2$ over the multiplicities $\nu$ of the local branch at the
point and at its infinitely near points \cite[Chapter~V, Example~3.9.3]{Hartshorne1977}. The
multiplicity at the point is $\nu_0$, so $\delta\ge\nu_0(\nu_0-1)/2$. If $\theta\ge3$, then $\nu_0\ge8$ and $\delta\ge28$.

Let $\theta=2$ and $\delta\le13$. Then $\alpha_1\alpha_2(\alpha_1\alpha_2-1)\le26$, so
$\alpha_1\alpha_2\le5$, and $\alpha_1=\alpha_2=2$. Hence $\beta_1\ge3$ and $\gamma$ are odd,
$\gamma>4\beta_1$, and $2\delta=2\beta_1+\gamma-3$. If $\beta_1\ge5$, then $\gamma\ge21$ and
$2\delta\ge28$. So $\beta_1=3$, the semigroup is $\sg{4,6,\gamma}$ with $\gamma\ge13$ odd, and
$\delta=(\gamma+3)/2\le13$ gives $\gamma\le23$.

The link of a local branch with the semigroup $\sg{4,6,\gamma}$ is the $(2,\gamma)$-cable of the
trefoil knot, which is the link of the local branch with the semigroup $\sg{2,3}$ of its first
characteristic pair \cite[Th\'eor\`eme~(1.2.1)]{Le1972}.
\end{proof}

\begin{lemma}[The cable lemma]\label{lem:cable}
Let $\mathcal K$ be the $(2,\gamma)$-cable of the trefoil knot $\mathcal K_1$, with $\gamma$ odd.
Let $\mathcal Y\to S^3$ be a connected covering of degree $\mu$ branched along $\mathcal K$. Assume
that the monodromy of a meridian of $\mathcal K$ is one cycle of length $5$ with all other points
fixed, and that $\mathcal Y$ is a rational homology sphere. Then $\mu\le12$.
\end{lemma}

The proof is in \cref{sec:cable}. Let $F$ satisfy $(\mathrm{Cpt})$ with $n=5$, and let $B_\zeta$ have two
characteristic pairs and $\delta(B_\zeta)\le13$. Then the map from the link of $(T,\zeta)$ to a small
sphere satisfies the hypotheses of \cref{lem:cable} with $\mu=\mu_\zeta$. Indeed, the link of $B_\zeta$ is
a $(2,\gamma)$-cable of the trefoil by \cref{lem:two-pairs}. As in the proof of
\cref{lem:models}\ref{lem:models:b}, the components over $\mathcal K$ are $R$, of index $5$ and of
degree $1$ over $\mathcal K$, and unramified components. The link of $(T,\zeta)$ is connected because
$T$ is normal, and it is a lens space by \cref{lem:global}\ref{lem:global:c}.

\subsection{The excesses}\label{subsec:proof-cusps}

The idea is to bound the total excess by the $\delta$-invariants for $n=5$, and to compute it
modulo $5$ for $n=10$. Let $F$ satisfy $(\mathrm{Cpt})$ with one of the three quadruples as
invariants. By
\cref{lem:global}\ref{lem:global:a}, the excesses $\mu_\zeta-n$ add up to the total excess $N-1-n$. By
\cref{lem:global}\ref{lem:global:b}, the $\delta$-invariants $\delta(B_\zeta)$ add up to at most the
number of gaps of $\Gamma_D$, which is at most $13$. In particular, $\delta(B_\zeta)\le13$ for every
$\zeta\in R$.
By \cref{lem:two-pairs}, each $B_\zeta$ has at most two characteristic pairs, and
$\delta(B_\zeta)\ge8$ if it has two. By \cref{lem:models}\ref{lem:models:a}, $\mu_\zeta=n$ if
$B_\zeta$ is smooth.

\emph{The quadruples with $n=5$.} We show that every $\zeta\in R$ satisfies
\begin{equation}\label{eq:excess}
  \mu_\zeta-5\le\delta(B_\zeta)+[p_\zeta\ne1],
\end{equation}
where $[p_\zeta\ne1]$ is $1$ if $p_\zeta\ne1$ and $0$ otherwise.
If $B_\zeta$ is smooth, then $\mu_\zeta=5$. If $B_\zeta$ has one characteristic pair, it is topologically a
cusp $(\alpha,\beta)$ \cite[Theorem~5.5.8]{Wall2004} with $\delta(B_\zeta)\le13$. By \cref{lem:models}\ref{lem:models:b}, it gives a
numerical local model for $n=5$ with the local degree $\mu_\zeta$ and the order $p_\zeta$. So
$(\alpha,\beta;\mu_\zeta,p_\zeta)$ is a row of \cref{tab:models} by
\cref{prop:models-list}\ref{prop:models-list:a}. Every row of \cref{tab:models} satisfies \eqref{eq:excess}.
If $B_\zeta$ has two characteristic pairs, then $\mu_\zeta\le12$ by \cref{lem:cable}, and
$\delta(B_\zeta)\ge8$. So $\mu_\zeta-5\le7<\delta(B_\zeta)$.

By \cref{lem:global}\ref{lem:global:c}, at most one point $\zeta$ has $p_\zeta\ne1$. Summing
\eqref{eq:excess} over $\zeta\in R$ gives $N-6\le\#(\mathbb N\setminus\Gamma_D)+1$. For
$(16,5,3,\sg{6,9,5})$, this reads $10\le8$, and for $(21,5,2,\sg{8,12,7})$, it reads $15\le14$.
Both are false.

\emph{The quadruple $(22,10,1,\sg{4,6,3})$.} As $d_H=1$, every $\zeta\in R$ has $p_\zeta=1$ by
\cref{lem:global}\ref{lem:global:c}, and $\delta(B_\zeta)\le3$. As $3<8$, every singular local
branch $B_\zeta$ has one characteristic pair, so it is topologically a
cusp. By \cref{lem:models}\ref{lem:models:b} and \cref{prop:models-list}\ref{prop:models-list:b},
$\mu_\zeta$ is $15$ or $20$ at a singular local branch, and
$\mu_\zeta=10$ at a smooth one. So every excess $\mu_\zeta-10$
is a multiple of $5$, and so is their sum. The total excess $22-1-10=11$ is not. \qed

\begin{remark}[The data $\mathfrak S(1)$]\label{rem:S1-cusps}
The same conditions do not exclude the invariants
$(9,2,1,\sg{16,12,23})$ of the numerical data $\mathfrak S(1)$ of \cite[(\OBeqSone)]{PaperI}. For $n=2$, the numbers $\iota_b=2$, $m_b=3$,
$m_f=1$ and one special point of ramification index $1$ over the cone point of order $2$ form a numerical local
model over the cusp $(2,3)$ with the local degree $\mu=3$. Over the cone point of order $2$, there
are this point and one point of ramification index $2$, over that of order $3$, there is one point of ramification index $3$,
and $p=3\cdot2/(1\cdot2\cdot3)=1$. Six points $\zeta$ with such models satisfy the conditions of
\cref{lem:global,lem:models}. Indeed, their excesses add up to $6=9-1-2$, their $\delta$-invariants add
up to $6$, and $\sg{16,12,23}$ has $45$ gaps.
\end{remark}
\section{Open questions}\label{sec:open}

The count of numerical local models of \cref{sec:models,sec:proof} applies to the First Framework of
\cite[\S\S2--3]{Borisov2019} \textup{(}\cref{prop:borisov}\textup{)}. Does it, or a variant of it, apply to
the other frameworks of \cite[\S\S4--5]{Borisov2019}?

\appendix
\crefalias{section}{appendix}
\section{Proof of the cable lemma}\label{sec:cable}

This appendix proves \cref{lem:cable}, in the notation of the lemma.

The idea is to cut $\mathcal Y$ along the tori over the boundary of a neighborhood of the
trefoil. As $\mathcal Y$ is a rational homology sphere, the pieces form a tree and their bases
are spheres. An Euler characteristic count on the pieces over the exterior of the trefoil then
bounds the number of sheets far from the branch locus by half the number of sheets near it.

Let $\mathcal V$ be a tubular neighborhood of $\mathcal K_1$ that contains $\mathcal K$,
$\mathcal E=S^3\setminus\operatorname{int}\mathcal V$ the exterior of the trefoil, and $\mathcal C$
the cable space, the complement in $\mathcal V$ of an open tubular neighborhood of $\mathcal K$. Choose a
base point on $\partial\mathcal V$, and let the fiber of the covering be $\{1,\dots,\mu\}$. The fundamental
group of $S^3\setminus\mathcal K$ is the amalgamated product of $\pi_1(\mathcal E)$ and $\pi_1(\mathcal C)$ over
$\pi_1(\partial\mathcal V)$ \cite[Theorem~1.20]{Hatcher2002}.

\emph{(1) The cable space.} The space $\mathcal C$ is the mapping torus of a disc with two points removed,
and $\pi_1(\mathcal C)=\langle\mathfrak a,\mathfrak b\rangle\rtimes\langle\mathfrak t\rangle$. Here,
$\mathfrak a$, $\mathfrak b$ are meridians of the two strands of $\mathcal K$, and $\mathfrak t$
goes once around $\mathcal V$. Conjugation by $\mathfrak t$ maps $\mathfrak a$ to a conjugate of
$\mathfrak b$ and $\mathfrak b$ to a conjugate of $\mathfrak a$, because $\gamma$ is odd. The
product $\mathfrak a\mathfrak b$ is the meridian $\mathfrak m_1$ of $\mathcal V$, and it commutes with
$\mathfrak t$. The monodromies of $\mathfrak a$ and $\mathfrak b$ are cycles of length $5$. Let
$\operatorname{supp}\mathfrak a$ and $\operatorname{supp}\mathfrak b$ be their supports. Let
$\Omega_0$ be the orbit of $\pi_1(\mathcal C)$ that contains $\operatorname{supp}\mathfrak a$.
\begin{itemize}
\item If the supports meet, then $\langle\mathfrak a,\mathfrak b\rangle$ is transitive on their
union and fixes the other points, and $\mathfrak t$ maps supports to supports. So $\Omega_0$ is
this union, and $|\Omega_0|\le9$.
\item If they are disjoint, $\mathfrak t$ exchanges them. Then $\Omega_0$ is their union and
$|\Omega_0|=10$. The monodromy of $\mathfrak m_1$ on $\Omega_0$ consists of two cycles of length
$5$, and $\langle\mathfrak m_1,\mathfrak t\rangle$ is transitive on $\Omega_0$.
\end{itemize}
On the other orbits $\Omega_i$ \textup{(}$i\ge1$\textup{)} of $\pi_1(\mathcal C)$, the elements
$\mathfrak a$, $\mathfrak b$ and $\mathfrak m_1$ act as the identity and $\mathfrak t$ acts
cyclically. Each $\Omega_i$ corresponds to one torus over $\partial\mathcal V$.

\emph{(2) The tree.} Cut $\mathcal Y$ along the tori over $\partial\mathcal V$, and consider the graph whose
vertices are the pieces and whose edges are the tori. As $\mathcal Y$ is a rational homology
sphere, this graph is a tree. Each piece is Seifert fibered \cite[Lemma~8.1]{JankinsNeumann1983},
and its base surface has genus $0$. Otherwise, the
preimage in the piece of a non-separating simple closed curve on the base would be a
non-separating torus in $\mathcal Y$, and the first Betti number of $\mathcal Y$ would be positive. The orbits of $\pi_1(\mathcal C)$
correspond to the pieces over $\mathcal V$, and the orbits of $\pi_1(\mathcal E)$ to the pieces over
$\mathcal E$. The pieces of the orbits $\Omega_i$, $i\ge1$, are leaves of the tree. As the tree is
connected, each piece $\Omega'_j$ over $\mathcal E$ is joined to the piece of $\Omega_0$ by exactly one
torus, and all its other tori join it to pieces $\Omega_i$ with $i\ge1$.

\emph{(3) The exterior of the trefoil.} The center of
$\pi_1(\mathcal E)=\langle\mathsf x,\mathsf y\mid\mathsf x^2=\mathsf y^3\rangle$ \cite[Example~1.24]{Hatcher2002} is generated by
$\mathsf z=\mathsf x^2$, and the quotient is $\mathrm{PSL}_2(\Z)\cong\Z/2*\Z/3$. On an orbit
$\Omega'_j$, all cycles of $\mathsf z$ have the same length $q_j$, and $\mathrm{PSL}_2(\Z)$ acts
transitively on $\mathcal Q_j=\Omega'_j/\langle\mathsf z\rangle$. The tori of this piece
correspond bijectively to the cycles of the image of $\mathfrak m_1$ on $\mathcal Q_j$,
because the peripheral subgroup is generated by $\mathfrak m_1$ and $\mathsf z$, because a
regular fiber meets a meridian disc of $\mathcal V$ once. We call the length of such a cycle its \emph{width}. On a torus that leads to an
orbit $\Omega_i$ with $i\ge1$, $\mathfrak m_1$ acts as the identity, so the width is $1$ and
$|\Omega_i|=q_j$. Let $k_j$ be the number of these tori and $w_j$ the width of the torus
that leads to $\Omega_0$. Then
\[
  |\Omega_0|=\sum_jq_jw_j,\qquad \mu-|\Omega_0|=\sum_jq_jk_j,\qquad
  |\mathcal Q_j|=k_j+w_j .
\]
Let $s_2$, $s_3$ be the numbers of fixed points on $\mathcal Q_j$ of the generators of
order $2$ and $3$. The base surface of the piece is a sphere with $k_j+1$ discs removed, so its
Euler characteristic is $1-k_j$. It is an orbifold covering of degree
$|\mathcal Q_j|$ of the disc with two cone points of orders $2$ and $3$. Over these cone
points, it has $(|\mathcal Q_j|+s_2)/2$ and $(|\mathcal Q_j|+2s_3)/3$ points, and
the disc without the cone points has Euler characteristic $-1$. Hence
\[
  1-k_j=-|\mathcal Q_j|+\frac{|\mathcal Q_j|+s_2}2
  +\frac{|\mathcal Q_j|+2s_3}3 ,
\]
that is, $5k_j=6+w_j-3s_2-4s_3$.
In particular, $k_j\le(6+w_j)/5$. Hence $k_j\le w_j/2$. For $w_j\ge4$, this
holds because $(6+w_j)/5\le w_j/2$. For $w_j=1$, we have $k_j\le1$, and
$k_j=1$ would give $3s_2+4s_3=2$, which is impossible. So $k_j=0$. For $w_j=2,3$, we
have $k_j\le(6+w_j)/5<2$, so $k_j\le1\le w_j/2$.

\emph{(4) The bound.} If $|\Omega_0|\le8$, then $\mu-|\Omega_0|\le|\Omega_0|/2$, so $\mu\le12$.
If $|\Omega_0|=9$, the supports of the monodromies of $\mathfrak a$ and $\mathfrak b$ have
exactly one point in common, and $\mathfrak m_1=\mathfrak a\mathfrak b$ acts on $\Omega_0$ as one
cycle of length $9$. So $\Omega_0$ corresponds to one torus, there is one piece $\Omega'_j$ over
$\mathcal E$, and $q_jw_j=9$. In each of the cases $(q_j,w_j)=(1,9)$, $(3,3)$, $(9,1)$, we get
$q_jk_j\le3$, because $k_j\le(6+w_j)/5$, and $k_j=0$ for $w_j=1$. So
$\mu=|\Omega_0|+q_jk_j\le12$. If $|\Omega_0|=10$, then $\Omega_0$ corresponds to one torus,
there is one piece $\Omega'_j$ over $\mathcal E$, and $q_jw_j=10$. The monodromy of $\mathfrak m_1$
on $\Omega_0$ consists of two cycles of length $5$, whose length is a multiple of $w_j$, so
$w_j\in\{1,5\}$. If $w_j=5$, then $q_j=2$, and $5k_j=11-3s_2-4s_3$ gives
$k_j\le1$, as $k_j=2$ would give $3s_2+4s_3=1$. So $\mu\le12$. If $w_j=1$, then
$k_j=0$ and $\mu=10$. \qed
\section{Computations and formalization}\label{sec:computations}

Two steps of the proof of \cref{thm:cusps} are finite enumerations, namely the numerical local models of
\cref{prop:models-list}\ref{prop:models-list:a} \textup{(}\cref{tab:models}\textup{)}, with the consequence of
\cref{prop:models-list}\ref{prop:models-list:b} that the proof uses, and the case $(22,10,1,\sg{4,6,3})$
in \cref{subsec:proof-cusps}. They are proved in Lean~4 with Mathlib, together with the counting
argument of \cref{subsec:proof-cusps}, and repeated by a Python script.
The script and the Lean files are in the public repository \cite{LeanRepo}, which also contains
the Lean files of \cite{PaperI}.

\subsection{Script}

The script \texttt{local\_models\_over\_cusps.py} is in the folder \texttt{scripts} of the
repository. It computes \cref{tab:models}, the numbers of gaps in
\cref{lem:global}\ref{lem:global:b}, the local branches with two characteristic pairs and $\delta\le13$
of \cref{lem:two-pairs}, and the numerical local models over the cusps with $\delta\le3$ for
$n=10$ in \cref{prop:models-list}\ref{prop:models-list:b}.

\subsection{Formalization}

The formal statements are about integers and finite lists. Every geometric fact enters as a
hypothesis of the following structures, and each hypothesis is a statement proved in this paper.
A \texttt{Model} \textup{(}file \texttt{LocalModels}\textup{)} is a numerical local model over a
cusp. The predicate \texttt{Model.Valid} consists of the conditions of \cref{def:local-model} with
$m_f=n/\iota_b$, namely the description of the points over the cone points, \ref{def:local-model:i},
\ref{def:local-model:ii} and the integrality of $p$ in \ref{def:local-model:iii}. Condition
\ref{lem:models:iv} of \cref{lem:models} is not assumed. A \texttt{Config} for the numbers
$(N,n,d_H)$ and a number of gaps is a list of the points of $R$ with a singular local branch. Each point of
the list carries either a cusp with a valid model or a local branch with at least two characteristic
pairs. Such a local branch carries $\delta\ge8$ \textup{(}\cref{lem:two-pairs}\textup{)}, $\mu_\zeta\le12$
if $n=5$ \textup{(}\cref{lem:cable}, which is proved for local branches with $\delta\le13$, the only ones
in the configurations used\textup{)}, and $\mu_\zeta\ge n$, which the exclusions do not use.
The list satisfies \cref{lem:global}\ref{lem:global:a},\,\ref{lem:global:b} and the condition on
the orders from \cref{lem:global}\ref{lem:global:c}. By \cref{lem:models}\ref{lem:models:a}, the
points that are left out have $\mu_\zeta=n$ and $p_\zeta=1$.

A \texttt{GConfig} \textup{(}file \texttt{LocalBranches}\textup{)} is the same list, in which
the conditions $\delta\ge8$ and $\mu_\zeta\le12$ on the local branches with at least two characteristic
pairs are not assumed. A local branch with two characteristic pairs is a \texttt{TwoPairs}, given by its
semigroup $\sg{\alpha_1\alpha_2,\beta_1\alpha_2,\gamma}$ with the conditions of the first sentence
of \cref{lem:two-pairs}, and its $\delta$-invariant is the formula of that lemma. A local branch with
$\theta\ge3$ characteristic pairs is given by its multiplicity $\nu_0\ge2^\theta$ and
$2\delta\ge\nu_0(\nu_0-1)$, as in the proof of \cref{lem:two-pairs}. If $n=5$ and $\delta\le13$, a point
with two characteristic pairs carries, for its local degree $\mu_\zeta$, the numbers of the proof of
\cref{lem:cable} in \cref{sec:cable}, which form a \texttt{CableData}. These are
$|\Omega_0|\le10$ from step~(1) of that proof, and the numbers $q_j,w_j>0$, $k_j$, $s_2$, $s_3$ of
each piece over the exterior $\mathcal E$ of the trefoil with $5k_j=6+w_j-3s_2-4s_3$ from
step~(3). They also include the sums $|\Omega_0|=\sum_jq_jw_j$ and $\mu_\zeta-|\Omega_0|=\sum_jq_jk_j$
from step~(3). Finally, by step~(4), there is one piece if $|\Omega_0|$ is $9$ or $10$, and its
width divides $5$ if $|\Omega_0|=10$. The conditions on a point are
\texttt{GBranch.Admissible}. The formula for $\delta$ gives $\delta\ge8$, and the numbers of the
proof of \cref{lem:cable} give $\mu_\zeta\le12$. Hence a \texttt{GConfig} with at most $13$ gaps gives
a \texttt{Config}.

The names in \cref{tab:lean} are in the namespace
\texttt{PlaneJacobian.Orevkov.LocalModels} of the files \texttt{LocalModels} and
\texttt{LocalBranches}, except
\texttt{cusps16}, \texttt{cusps21}, \texttt{cusps22} and \texttt{cusps\_values}, which are in the
namespace \texttt{PlaneJacobian.Orevkov.BoundaryData} of the file \texttt{Examples}. The files are
in the folder \texttt{PlaneJacobian/Orevkov}, written for Lean v4.37.0-rc1 and Mathlib at the tag of
the same name. They contain no \texttt{sorry} and declare no axioms.

The hypotheses are satisfiable. The numerical data $\mathfrak S(1)$, with the semigroup
$\sg{16,12,23}$ of $45$ gaps \textup{(}\texttt{ncard\_gaps\_16\_12\_23}\textup{)}, admit a
\texttt{Config} \textup{(}\texttt{nonempty\_config\_S1}, \cref{rem:S1-cusps}\textup{)}, and a
\texttt{GConfig} \textup{(}\texttt{nonempty\_gconfig\_S1}\textup{)}. The semigroup $\sg{4,6,13}$
with the local degree $12$ satisfies \texttt{GBranch.Admissible} for a local branch with two characteristic pairs and
$n=5$ \textup{(}\texttt{admissible\_two\_example}\textup{)}. %

\begin{table}[ht]
\small
\begin{tabular}{@{}p{0.47\textwidth}@{\quad}l@{}}
\toprule
Statement & Lean declarations\\\midrule
\cref{cor:cusps}: the three solutions satisfy the relations of \cite{PaperI} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{cusps16}, \texttt{cusps21}, \texttt{cusps22},
\texttt{cusps\_values}}\\[4pt]
\cref{prop:models-list}\ref{prop:models-list:a} and \cref{tab:models} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{Model.mem\_table},
\texttt{Model.table\_attained}}\\[4pt]
\cref{lem:two-pairs}: two characteristic pairs and $\delta\le13$ &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{two\_pairs}, \texttt{TwoPairs.of\_delta\_le}}\\[4pt]
\cref{lem:two-pairs}: $\delta\ge8$ from the formula for two characteristic pairs;
$\delta\ge28$ from $\nu_0\ge2^\theta$ and $2\delta\ge\nu_0(\nu_0-1)$ for $\theta\ge3$ &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{TwoPairs.two\_mul\_delta},
\texttt{TwoPairs.eight\_le\_delta}, \texttt{twentyEight\_le\_of\_many}}\\[4pt]
\cref{lem:cable}: $\mu\le12$ from the numbers of steps~(1)--(4) of its proof &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{CableData.mu\_le}}\\[4pt]
\cref{lem:global}\ref{lem:global:b}: the numbers of gaps $13$, $7$, $3$ &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{ncard\_gaps\_8\_12\_7},
\texttt{ncard\_gaps\_6\_9\_5}, \texttt{ncard\_gaps\_4\_6\_3}}\\[4pt]
\cref{subsec:proof-cusps}: for $n=5$, $\mu_\zeta-5\le\delta(B_\zeta)$, plus $1$ if $p_\zeta\ne1$; for $n=10$,
$\delta(B_\zeta)\le3$ and $p_\zeta=1$, the number $5$ divides $\mu_\zeta-10$ &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{Model.table\_jump}, \texttt{jump\_le\_5},
\texttt{Model.dvd\_jump\_10}}\\[4pt]
\cref{thm:cusps}: the three quadruples are excluded &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{isEmpty\_config\_16}, \texttt{isEmpty\_config\_21},
\texttt{isEmpty\_config\_22}}\\[4pt]
\cref{thm:cusps}: the three exclusions, with $\delta\ge8$ and $\mu_\zeta\le12$ proved and with
the numbers of gaps of the semigroups &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{GConfig.toConfig}, \texttt{isEmpty\_gconfig\_16},
\texttt{isEmpty\_gconfig\_21}, \texttt{isEmpty\_gconfig\_22}}\\\bottomrule
\end{tabular}
\caption{Statements of this paper and their formal counterparts.}\label{tab:lean}
\end{table}

\end{document}